\documentclass[11pt,letterpaper]{article}
\usepackage{my_style}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{dsfont}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\one}{\mathds{1}}
\newcommand{\bydef}{:=}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\Alg}{\mathrm{Alg}}
\newcommand{\St}{\mathrm{St}}
\newcommand{\LL}{\mathbf{L}}
\newcommand{\dist}{\mathrm{dist}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}
\theoremstyle{definition}
\newtheorem{Theorem}{Theorem}
\newtheorem{Proposition}{Proposition}
\newtheorem{Lemma}{Lemma}
\newcommand{\F}{\mathcal{F}}
\newcommand{\FMED}{\F_{A:C|B}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\orderednorm}[1]{\norm{#1}_{A:C|B}}
\newcommand{\ii}{\mathrm i}
\newcommand{\E}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\allowdisplaybreaks

\begin{document}

\title{Global Markov property of quantum Gibbs states}
\author[1]{Isaac H.~Kim}
\affil[1]{Department of Computer Science, University of California, Davis}

\date{}
\maketitle
\begin{abstract}
We prove the global Markov property of quantum Gibbs states of arbitrary locally interacting quantum many-body systems, with a prefactor linear in the boundary size and a decay length that grows at most linearly in the inverse temperature at low temperatures. We also discuss extensions of this bound to the Markov entropy decomposition of the free energy and conditional mutual information of any state close to the Gibbs state. The proof is based on a bound between two convex optimization problems, related by analyticity. This bound relates a convex relaxation of the free energy to a locality bound on dynamics. 
\end{abstract}

\section{Introduction}
\label{sec:intro}

In physics, correlations are typically quantified by correlation functions. For instance, one way to detect ferromagnetic order is to compute the correlation function of two spins far away from each other. However, there are forms of long-range correlation which are difficult to detect this way. A well-known example is the ground state of the toric code~\cite{kitaev2003fault}. There, the connected correlation function of any two sufficiently distant local observables is identically zero. Nonetheless, there is a certain linear combination of entanglement entropies, known as the \emph{conditional mutual information}, that serves as a signature of topological order~\cite{Levin2006,Kitaev2006,kim2023universal}. Conditional mutual information has also played an important role in the entanglement bootstrap~\cite{shi2020fusion} and, more recently, in the study of mixed-state phases~\cite{sang2025stability}.

From the perspective of quantum information theory, the nonnegativity of conditional mutual information is precisely the strong subadditivity of quantum entropy~\cite{lieb1973proof}. Moreover, states with zero conditional mutual information admit an exact recovery map~\cite{petz1988sufficiency} and have a particularly simple structure~\cite{hayden2004structure}. Such states are called quantum Markov chains. States with small conditional mutual information are often called approximate quantum Markov chains~\cite{fawzi2015quantum}.

A very natural question is whether the states appearing in nature are approximate quantum Markov chains. For a system in thermal equilibrium at a finite temperature, let us partition the entire system into three regions $A,B,C$ such that $A$ and $C$ are far apart (Fig.~\ref{fig:tripartition}). Classically, if the distance between the two is larger than the interaction range, the conditional mutual information between $A$ and $C$, conditioned on $B$, is identically zero. This observation generalizes to the quantum case if the interactions commute with each other~\cite{brown2012quantum}. However, for general quantum systems it is far from obvious if the same statement holds, even approximately. 

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=0.6pt]
  \draw[fill=tikzblue!45] (-2.15,-2.15) rectangle (2.15,2.15);
  \draw[fill=white] (-1.60,-1.60) rectangle (1.60,1.60);
  \draw[fill=tikzblue!45] (-0.80,-0.80) rectangle (0.80,0.80);
  \node at (0,0) {$A$};
  \node at (0,1.20) {$B$};
  \node at (0,1.875) {$C$};
  \draw[<->,>=Stealth,thin] (0.84,0) -- node[above] {$r$} (1.56,0);
\end{tikzpicture}
\caption{The regions $A$, $AB$, and $ABC$ are concentric squares and $r=\dist(A,C)$.}
\label{fig:tripartition}
\end{figure}

There has been substantial progress on this question. In one spatial dimension, Kato and Brand{\~a}o~\cite{kato2019quantum} proved a stretched exponential bound at any finite temperature, which was subsequently improved to an exponential bound by Kuwahara~\cite{kuwahara2024clustering}. In higher dimensions, it is useful to distinguish between the \emph{local} and the \emph{global} Markov properties~\cite{kuwahara2024clustering,chen2025quantum}. In the former, one of the two regions, say $A$, is of constant size, whereas in the latter both $A$ and $C$ can be macroscopic. At sufficiently high temperatures, the global Markov property is by now well established~\cite{kato2025clustering,bakshi2025dobrushin,kim2026uniformly}; see also Refs.~\cite{kuwahara2020clustering,kuwahara2025erratum}. At arbitrary finite temperatures, Kuwahara~\cite{kuwahara2024clustering} obtained a bound for $A$ and $C$ both of constant size, and Chen and Rouz\'e~\cite{chen2025quantum} proved the local Markov property. Yang~\cite{yang2026improved} subsequently improved the prefactor in the latter bound from exponential in the volume of $A$ to exponential in its boundary size.

In this paper, we prove the global Markov property of quantum Gibbs states of locally interacting spin systems in arbitrary spatial dimensions at any finite temperature. Specifically, we show that the conditional mutual information decays exponentially with the distance between $A$ and $C$, with a prefactor linear in the boundary size of $A$ (Theorem~\ref{thm:cmi}). The linear dependence on the boundary size is optimal, and physical arguments suggest that the temperature dependence of the decay rate is also optimal up to numerical constants. In particular, for fixed interaction strength, the decay length grows at most linearly in the inverse temperature at low temperatures.

In fact, our main result follows from a more general statement about an arbitrary state. The same bound holds if we add to the right-hand side the relative entropy of the state with respect to the Gibbs state (Theorem~\ref{thm:arbitrary}). Both statements follow from a bound on the error of a convex relaxation of the free energy problem~\cite{poulin2011markov,ferris2013algorithms,scalet2025classical} (Theorem~\ref{thm:med}). The main observation underlying our proof is that one can bound the error incurred in this relaxation in terms of the locality of the real-time evolution generated by the Hamiltonian.

The rest of the paper is structured as follows. In Section~\ref{sec:overview}, we state our main results and give an overview of the proof. In Section~\ref{sec:strip}, we derive an integral bound on the error of the relaxation in terms of the real-time evolution. We establish the requisite locality bound in Section~\ref{sec:locality} and combine these two results in Section~\ref{sec:constants} to prove Theorem~\ref{thm:med}. We discuss some open questions in Section~\ref{sec:discussion}.

\vspace{0.25cm}

\textbf{AI Statement}: The main proofs in this paper were discovered by ChatGPT Astra 6.3. Below we describe the author's interaction with the AI model. With the goal of proving the global Markov property, the author supplied his unpublished note that can upper bound conditional mutual information in terms of an arbitrary Lindbladian, which only yielded a bound inferior to that of Chen and Rouz\'e~\cite{chen2025quantum}. The AI model noticed several tweaks that can generalize the bound to an arbitrary quantum channel subject to some linear constraints. The resulting upper bound can be quantified as an energy difference between two states, one of which is the Gibbs state and the other is the state obtained from the aforementioned channel.

The model used the Petz map~\cite{petz1988sufficiency} for this channel and discovered an intricate chaining argument involving a continuous family of erasure/depolarizing channels, establishing a subexponential bound on conditional mutual information with a linear dependence on the boundary size of one of the subregions. However, the model proved that the approach can only yield a decay profile of $\exp(-c\sqrt{r} \log r)$, where $r$ is the distance between the two subregions and $c$ is a constant. The author insisted on replacing the Petz map by any channel that satisfies the linear constraints. This did not lead to much progress.

The author noticed that another part of the proof in the subexponential decay was a slight variant of a bound on relative entropy by Junge et al.~\cite{junge2018universal}. Like in Ref.~\cite{junge2018universal}, the proof's origin is based on complex analysis. Indeed, the heart of the proof in Ref.~\cite{junge2018universal} is based on the Hadamard three-line theorem~\cite[Appendix to IX.4]{reed1975methods}, whose proofs rely on properties of holomorphic functions. For this reason, the author suggested that the AI model formulate the energy difference minimization in a complex-analytic framework instead of aiming to construct explicit channels. The AI model found exactly such a connection, the results of which are the main results of this paper. 

The AI model prepared the original draft of this paper, which the author subsequently edited extensively. The author verified the proofs and takes full responsibility for the content of this paper.

\section{Overview}
\label{sec:overview}
Consider a spin system on a finite box $\Lambda\subseteq\ZZ^D$ equipped with the graph
distance. We shall denote subsets of $\Lambda$, referred to as \emph{regions}, by capital Roman letters. For a region $A\subset \Lambda$, we define $\partial A$ as the set of sites in $A$ that have a nearest neighbor in $\Lambda \setminus A$. 

For each spin $x$, we assign a finite-dimensional Hilbert space $\calH_x$ of dimension at most $d$. For a region $Y\subseteq\Lambda$, let $\calH_Y=\bigotimes_{x\in Y}\calH_x$, $\Alg_Y=\LL(\calH_Y)$ and $\St_Y=\St(\Alg_Y)$, representing the Hilbert space, the algebra of operators, and the set of states on the region, respectively. We use the same symbol for a state and its density matrix, so that $\rho(O)=\Tr(\rho O)$. For $X\subseteq Y$ we identify $\Alg_X$ with a subalgebra of $\Alg_Y$ by tensoring with $\one_{Y\setminus X}$ and write
$\rho|_X=\Tr_{Y\setminus X}\rho$ for the restriction of $\rho\in\St_Y$. Throughout this paper we consider a local Hamiltonian on $\Lambda$, satisfying the following set of conditions. Let $H=\sum_Z h_Z$ with self-adjoint $h_Z\in\Alg_Z$, $\operatorname{diam}(Z)\le r_H$ and $\sup_x\sum_{Z\ni x}\norm{h_Z}\le J$. We take $\beta,J\ge0$ and set $Z_\beta=\Tr\E^{-\beta H}$ and $\sigma=\E^{-\beta H}/Z_\beta$. We assume $r_H\ge1$. All numerical constants, including those implicit in $\lesssim$, depend only on $D$, $d$, and $r_H$.

The main result of this paper concerns conditional mutual information. Let $A,B,C$ be a partition of $\Lambda$. For $\rho\in\St_{ABC}$, its conditional mutual information is
\begin{equation}
 I(A:C|B)_\rho\bydef S(\rho|_{AB})+S(\rho|_{BC})-S(\rho|_B)-S(\rho),
 \qquad S(\rho)=-\Tr(\rho\log\rho),
\end{equation}
where we use the natural logarithm. In particular, if $I(A:C|B)_\rho=0$, we say $\rho$ is a \emph{quantum Markov chain}. Our main result establishes that general Gibbs states form an approximate quantum Markov chain.
\begin{Theorem}[Decay of conditional mutual information]\label{thm:cmi}
There are constants $M,c>0$ such that
\begin{equation}
 I(A:C|B)_\sigma
 \le M(1+\beta J)\,|\partial A|\left(\frac{\beta J}{1+\beta J}\right)^{c\,\dist(A,C)}.
\end{equation}
\end{Theorem}

For $\beta J>0$, Theorem~\ref{thm:cmi} gives a decay rate of $c\log(1+1/(\beta J))$. We expect this temperature dependence to be optimal up to numerical constants. At low temperatures, the conformal field theory prediction for the entropy of an interval~\cite{calabrese2004entanglement} gives a decay length of order $\beta J$ for a critical spin chain with velocity of order $J$. At high temperatures, the cluster expansion~\cite{kim2026uniformly} suggests a decay rate of order $\log(1/(\beta J))$.

Finally, to see why the dependence on $|\partial A|$ cannot be improved, recall that conditional mutual information is additive. Take independent parallel copies of a chain with nonzero conditional mutual information between its endpoints given the remaining spins and let $A$ and $C$ be the two opposite end faces. Both $|\partial A|$ and the conditional mutual information grow linearly in the number of copies.

In fact, there is a more general statement to be made. 
\begin{Theorem}[Conditional mutual information of arbitrary states]\label{thm:arbitrary}
For any $\rho\in\St_{ABC}$, with the same constants,
\begin{equation}
 I(A:C|B)_\rho
 \le D(\rho\Vert\sigma)+M(1+\beta J)\,|\partial A|\left(\frac{\beta J}{1+\beta J}\right)^{c\,\dist(A,C)} .
\end{equation}
Here $D(\rho\Vert\sigma)=\Tr(\rho(\log\rho-\log\sigma))$ is the
quantum relative entropy.
\end{Theorem}

There are several physical interpretations of Theorem~\ref{thm:arbitrary}. First, $D(\rho\Vert\sigma)$ is the excess free energy of $\rho$. Thus a state with small excess free energy has small conditional mutual information once $A$ and $C$ are sufficiently far apart. Bergamaschi et al.~\cite{bergamaschi2025structural} established a related local Markov property for metastable states of a class of Gibbs samplers. Second, let us compare this result with the mutual information area law of Wolf et al.~\cite{wolf2008area}, who showed that $I(A:BC)_\sigma\lesssim\beta J|\partial A|$. Their variational argument and the chain rule give $I(A:C|B)_\rho\le D(\rho\Vert\sigma)+O(\beta J|\partial A|)$ for any state $\rho$. Theorem~\ref{thm:arbitrary} shows that conditioning on $B$ allows the boundary term to decay exponentially with $\dist(A,C)$ while retaining the coefficient one in front of the relative entropy. Third, a large conditional mutual information of $\rho$ yields an obstruction to approximating $\rho$ by a Gibbs state of a locally interacting Hamiltonian.

Theorem~\ref{thm:arbitrary} turns out to be a simple consequence of a statement involving a convex relaxation of the free energy problem known as the Markov entropy decomposition (MED)~\cite{poulin2011markov,ferris2013algorithms,scalet2025classical}. This is close to the heart of our main proof. See Ref.~\cite{globerson2007approximate} for the classical counterpart of MED and Refs.~\cite{fawzi2024entropy,fawzi2024certified} for related convex relaxations. For $\rho\in\St_{ABC}$, let us define the free energy $\F(\rho)=\beta\rho(H)-S(\rho)$ and its optimal value $\F^\star=\min_{\rho\in\St_{ABC}}\F(\rho)=\F(\sigma)=-\log Z_\beta$. Let $r=\dist(A,C)$. For $r>r_H$, we can write $H=H_L+H_R$, where $H_L=\sum_{Z\subseteq AB}h_Z\in\Alg_{AB}$ and $H_R=H-H_L\in\Alg_{BC}$. We say that $\omega_{AB}\in\St_{AB}$ and $\omega_{BC}\in\St_{BC}$ are \emph{consistent} if $\omega_{AB}|_B=\omega_{BC}|_B=\omega_B$. For such a pair, we define the MED free energy by
\begin{equation}
 \FMED(\omega_{AB},\omega_{BC})\bydef
 \beta\big(\omega_{AB}(H_L)+\omega_{BC}(H_R)\big)
 -(S(\omega_{AB})+S(\omega_{BC})-S(\omega_B)),
\end{equation}
wherein notably the energy and the entropy are replaced by quantities computable from $\omega_{AB}$ and $\omega_{BC}$. Let $\FMED^\star$ denote the minimum of $\FMED(\omega_{AB},\omega_{BC})$ over all consistent pairs, including those that admit no joint extension. It is a simple fact that $\F^\star-\FMED^\star \ge 0$~\cite{poulin2011markov}. We show the following.
\begin{Theorem}[Accuracy of the Markov entropy decomposition]\label{thm:med}
There are numerical constants $M,c>0$ such that for $\dist(A,C)>r_H$,
\begin{equation}
 \F^\star-\FMED^\star
 \le M(1+\beta J)\,|\partial A|\left(\frac{\beta J}{1+\beta J}\right)^{c\,\dist(A,C)} .
\end{equation}
\end{Theorem}

\begin{proof}[Proof of Theorem~\ref{thm:arbitrary}]
First suppose $r>r_H$. Evaluating $\FMED$ at the marginals of $\rho$ leaves the energy unchanged and increases the entropy by $I(A:C|B)_\rho$ (see also Ref.~\cite{scalet2025classical}). Since $D(\rho\Vert\sigma)=\F(\rho)-\F^\star$, we have
\begin{equation}
\begin{aligned}
 I(A:C|B)_\rho-D(\rho\Vert\sigma)
 &=\F^\star-\FMED(\rho|_{AB},\rho|_{BC})\\
 &\le \F^\star-\FMED^\star .
\end{aligned}
\end{equation}
Theorem~\ref{thm:med} bounds the right-hand side. For $r\le r_H$, we use the area law for arbitrary states discussed above. This suffices since we may choose $c r_H\le1$, in which case $(1+\beta J)(\beta J/(1+\beta J))^{cr}\ge\beta J$.
\end{proof}

Let us briefly discuss the proof of Theorem~\ref{thm:med}. It is based on a surprising inequality, proved in Proposition~\ref{prop:free-energy}, relating the Markov entropy decomposition to the locality of the time evolution generated by the underlying Hamiltonian. 
\begin{equation}
     \label{eq:key_inequality}
\F^\star-\FMED^\star
 \le \int_{\RR}\frac{\pi}{\sinh^2(\pi t)}
              \log\left(\orderednorm{\E^{-\ii\beta tH}}\right)\dd t 
\end{equation}
where
\begin{equation}\label{eq:cost}
 \orderednorm{X}\bydef\inf_{X=\sum_j L_j R_j}
              \sum_j\norm{L_j}\norm{R_j},
 \qquad L_j\in\Alg_{AB},\quad R_j\in\Alg_{BC} .
\end{equation}
It follows directly from Eq.~\eqref{eq:cost} that $\orderednorm{X}\ge\norm{X}$, where $\norm{\cdot}$ denotes the operator norm. Equality holds whenever $X=U_{AB}U_{BC}$ for unitaries $U_{AB}\in\Alg_{AB}$ and $U_{BC}\in\Alg_{BC}$.

From the Lieb-Robinson bound~\cite{hastings2004lsm,hastings2010locality}, one can show that $e^{-\ii\beta t H} \approx U_{AB} U_{BC}$ for some unitary matrices acting on $AB$ and $BC$, respectively. If this factorization were exact for all $t$, the right-hand side of Eq.~\eqref{eq:key_inequality} would vanish. Although the standard Lieb-Robinson bound controls the error in this approximation in the operator norm, we need to control the error in the stronger norm $\orderednorm{\cdot}$. By modifying the standard proof of the Lieb-Robinson bound, we obtain the following estimate (Proposition~\ref{prop:locality}).
\begin{equation}\label{eq:prop}
\log\left(\orderednorm{\E^{-\ii\beta tH}}\right)
 \lesssim |\partial A|\min\big\{v|t|,\ (vt)^2\E^{v|t|-\eta r}\big\},
\end{equation}
where, for $\beta J>0$, $v=O(1+\beta J)$ and $\eta=\Omega(1+\log(1+1/(\beta J)))$ govern the growth in time and the decay in distance, respectively.

Eq.~\eqref{eq:key_inequality} thus allows us to deduce an equilibrium property of a quantum many-body system from the locality of its real-time dynamics. Real-time locality has previously been used to derive static properties of Gibbs states via quantum belief propagation~\cite{hastings2007quantum,kuwahara2021improved,capel2025decay}; here it enters through a different route, namely analyticity. We anticipate that this insight will have broader applications.

\section{Free energy relaxation and dynamics}
\label{sec:strip}

To prove Eq.~\eqref{eq:key_inequality}, we first give a dual characterization of $\orderednorm{\cdot}$. The infimum in Eq.~\eqref{eq:cost} is finite since products $LR$ with $L\in\Alg_{AB}$ and $R\in\Alg_{BC}$ span $\Alg_{ABC}$. Concatenating decompositions gives the triangle inequality, and $\orderednorm{X}\ge\norm X$ ensures that $\orderednorm{\cdot}$ is a norm.

We call $\orderednorm{\cdot}$ the \emph{ordered norm} because the order of the factors in Eq.\eqref{eq:cost} matters. For any unitaries $U_{AB}$ and $U_{BC}$, we have
\begin{equation*}
 \orderednorm{U_{AB} X U_{BC}}=\orderednorm{X}.
\end{equation*}
Indeed, we can absorb $U_{AB}$ into each $L_j$ and $U_{BC}$ into each $R_j$ without changing their operator norms. Applying the inverses gives the reverse inequality. The operator norm is invariant under multiplication on either side by any unitary on $ABC$. For the ordered norm, this invariance can fail on either side. In fact, even $\orderednorm{U_{BC}U_{AB}}$ can be strictly larger than one.

For a complex linear functional $\ell$ on $\Alg_{ABC}$, the dual norm is
\begin{equation}
 \orderednorm{\ell}^*
 \bydef \sup_{\orderednorm{X}\le1}|\ell(X)|
 =\sup_{\substack{L\in\Alg_{AB},\,R\in\Alg_{BC}\\ \norm L,\norm R\le1}}|\ell(LR)|.
\end{equation}
Indeed, a bound of the form $|\ell(LR)|\le c\norm L\norm R$ on all ordered products is equivalent to $|\ell(X)|\le c\orderednorm{X}$ for all $X$, by summing over decompositions in Eq.~\eqref{eq:cost} and using $\orderednorm{LR}\le\norm L\norm R$. By finite-dimensional norm duality, $\orderednorm{X}=\max_{\orderednorm{\ell}^*\le1}|\ell(X)|$.

Fix a consistent pair of full-rank density matrices $\omega_{AB}$ and $\omega_{BC}$.
On the strip $0\le\Re z\le 1/2$, let
\begin{equation}
 \ell_z(X)\bydef\Tr(\omega_B^{z-1}\omega_{AB}^{1-z}X \omega_{BC}^{1-z}),\quad X\in\Alg_{ABC},\qquad
 f(z)\bydef\ell_z(\sigma^z).
\end{equation}
For each fixed system, $f$ is analytic and bounded on the strip, with $f(0)=1$.
The connection between the two optimizations is summarized by
\begin{equation}\label{eq:deriv}
 f'(0)=\F^\star-\FMED(\omega_{AB},\omega_{BC}), \quad
 |f(\ii t)|\le\orderednorm{\sigma^{\ii t}}.
\end{equation}
The equality follows by direct differentiation, while the inequality follows from $\orderednorm{\ell_{\ii t}}^*\le1$, which we prove below.

For an ordered product $LR$, define $P=\omega_B^{-1/2}\Tr_A(\omega_{AB}^{1-\ii t}L)$ and $Q=\Tr_C(R \omega_{BC}^{1-\ii t})\omega_B^{-1/2}$.
Taking the two partial traces gives $\ell_{\ii t}(LR)=\Tr_B(\omega_B^{\ii t}P Q)$.
The map $D_1\mapsto \omega_B^{-1/2}\Tr_A(\sqrt{\omega_{AB}} D_1)$ is a Hilbert-Schmidt
contraction since its adjoint $Y\mapsto\sqrt{\omega_{AB}}\, \omega_B^{-1/2}Y$ is an
isometry by $\omega_{AB}|_B=\omega_B$. Applying it to $\omega_{AB}^{1/2-\ii t}L$ gives
$\norm P_2\le\norm L$. Likewise, the adjoint of
$D_2\mapsto\Tr_C(D_2\sqrt{\omega_{BC}})\omega_B^{-1/2}$ is the isometry
$Y\mapsto Y \omega_B^{-1/2}\sqrt{\omega_{BC}}$ by $\omega_{BC}|_B=\omega_B$, giving $\norm Q_2\le\norm R$.
Hence
\begin{equation}
 |\ell_{\ii t}(LR)|\le\norm P_2\norm Q_2\le\norm L\norm R,
\end{equation}
establishing $\orderednorm{\ell_{\ii t}}^* \le 1$.

We are now in a position to bound $f'(0)$. Since $f(0)=1$ and $f'(0)$ is real, we have
\begin{equation*}
 f'(0)=\lim_{x\to0^+}\frac{\log|f(x)|}{x}.
\end{equation*}
Thus it suffices to bound $\log|f(x)|$ from above in terms of the boundary values of $f$. We have already bounded $|f(\ii t)|$ in Eq.~\eqref{eq:deriv}. It remains to bound $|f(z)|$ on the other edge of the strip.

For $z=1/2+\ii t$, the Hilbert-Schmidt norm of $\sigma^z$ is one and
\begin{equation}
 \norm{\omega_{BC}^{1-z} \omega_B^{z-1}\omega_{AB}^{1-z}}_2^2
 =\Tr(\omega_B^{\bar z-1}\omega_{BC} \omega_B^{z-1}\omega_{AB})
 =\Tr_B(\omega_B^{\bar z-1} \omega_B \omega_B^{z-1} \omega_B)=1.
\end{equation}
Thus $|f(z)|\le1$ on that edge. Since $\log|f|$ is subharmonic, we can apply the Poisson integral formula on the strip, as in the Hirschman refinement of the three-line theorem used in Refs.~\cite{junge2018universal,sutter2017multivariate}. Using the bounds on both edges, we obtain for $0<x<1/2$
\begin{equation}
 \log|f(x)|\le
 \int_{\RR}
 \frac{\sin(2\pi x)}{\cosh(2\pi t)-\cos(2\pi x)}
 \log\left(\orderednorm{\E^{-\ii\beta tH}}\right)\dd t .
\end{equation}
The unitaries $\E^{-\ii\beta tH}$ and $\E^{-\ii\beta tH_L}\E^{-\ii\beta tH_R}$ agree to first order at $t=0$. Since the latter has ordered norm one and all norms are equivalent in finite dimensions, $\log\left(\orderednorm{\E^{-\ii\beta tH}}\right)$ is $O(t^2)$ near zero and bounded uniformly in $t$ for each fixed system.

Dividing both sides by $x$ and taking $x\to0^+$, we obtain the following proposition by dominated convergence and minimization over consistent pairs. The extension to singular pairs follows by continuity.
\begin{Proposition}\label{prop:free-energy}
Let $H=H_L+H_R$ on a finite-dimensional tripartite system $ABC$, where $H_L\in\Alg_{AB}$ and $H_R\in\Alg_{BC}$ are self-adjoint. Then for any $\beta\ge0$,
\begin{equation*}
 \F^\star-\FMED^\star
 \le \int_{\RR}\frac{\pi}{\sinh^2(\pi t)}
 \log\left(\orderednorm{\E^{-\ii\beta tH}}\right)\dd t .
\end{equation*}
\end{Proposition}
\noindent
This establishes a connection between two seemingly unrelated quantities, free energy and real-time dynamics. Note that Proposition~\ref{prop:free-energy} requires neither geometric locality nor a bound on the interaction strength.

\section{Locality of dynamics}
\label{sec:locality}

In this section, we prove a locality bound for general time-dependent Hamiltonians. We then apply it to the time-independent Hamiltonian $H$ to bound the integrand in Proposition~\ref{prop:free-energy}. We assume $r=\dist(A,C)>r_H$ and $\beta J>0$. For $\beta J=0$, the ordered norm of the evolution is one and the MED relaxation is exact.

Let $K(s)=\sum_Z k_Z(s)$ be any piecewise continuous Hamiltonian with self-adjoint terms of range at most $r_H$ and $\sup_{s,x}\sum_{Z\ni x}\norm{k_Z(s)}\le J$. For $Y\subseteq\Lambda$, let $K_Y(s)=\sum_{Z\subseteq Y}k_Z(s)$ and let $U_Y(s)$ denote the evolution on $Y$ defined by
\begin{equation}
 U_Y'(s)=-\ii\beta K_Y(s)U_Y(s),\qquad U_Y(0)=\one.
\end{equation}
Write $U(t)=U_\Lambda(t)$ and $U(t,s)=U(t)U(s)^\dagger$. For $t\ge0$, let
\begin{equation}\label{eq:locality-sup}
 G_{A:C|B}(t)\bydef\sup_{K(\cdot)}\orderednorm{U(t)},
\end{equation}
where the supremum is over all such Hamiltonians on the same system. This quantity is finite by equivalence of norms and nondecreasing since we can set $K(s)=0$ for $s>t$.

We adapt the argument of Haah, Hastings, Kothari and Low~\cite[Lemma~6]{haah2021quantum} for the approximate factorization
\begin{equation}
 U(t)\simeq U_{AB}(t)Q(t),\qquad Q(t)\bydef U_B(t)^\dagger U_{BC}(t).
\end{equation}
The cited lemma bounds the error in the operator norm. To bound it in $\orderednorm{\cdot}$, we use the invariance established in Section~\ref{sec:strip}.

For $X\in\Alg_{BC}$, let $\tau_t^Y(X)=U_Y(t)^\dagger XU_Y(t)$ and define
\begin{equation}\label{eq:difference}
 D_X(t)\bydef U(t)\big(\tau_t^\Lambda(X)-\tau_t^{BC}(X)\big)
 =XU(t)-U(t)\tau_t^{BC}(X).
\end{equation}
Since $r>r_H$, the terms touching $C$ sum to $K_R(t)=K(t)-K_{AB}(t)=K_{BC}(t)-K_B(t)$. Direct differentiation gives
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}\big(U_{AB}(t)^\dagger U(t)Q(t)^\dagger\big)
 =-\ii\beta U_{AB}(t)^\dagger D_{K_R(t)}(t)Q(t)^\dagger .
\end{equation}
Integrating and using the invariance of the ordered norm, we obtain
\begin{equation}\label{eq:vol}
\begin{aligned}
 \orderednorm{U(t)}-1&\le\orderednorm{U(t)-U_{AB}(t)Q(t)}\\
 &\le\beta\int_0^t\orderednorm{D_{K_R(s)}(s)}\dd s .
\end{aligned}
\end{equation}

It therefore suffices to bound $\orderednorm{D_X(t)}$ for each local term $X$ touching $C$. We choose
\begin{equation*}
 \mu=\frac{2+\log(1+1/(\beta J))}{r_H},\qquad
 \eta=\mu-\frac{1}{r_H},\qquad v=v_0(1+\beta J),
\end{equation*}
where $v_0$ is a sufficiently large numerical constant. This choice gives $\beta J\E^{\mu r_H}=\E^2(1+\beta J)$.

The main difficulty in the following lemma is to obtain a bound with only one factor of $G_{A:C|B}(t)$, regardless of how many times we iterate the evolution equation.

\begin{Lemma}\label{lem:local}
For $X$ supported on $Z\subseteq BC$ of diameter at most $r_H$ and $t\ge0$,
\begin{equation}\label{eq:attached}
 \orderednorm{D_X(t)}\lesssim
 \norm X\, G_{A:C|B}(t)\,vt\,\E^{vt-\mu\dist(Z,A)} .
\end{equation}
\end{Lemma}

\begin{proof}
For fixed $X$, differentiating $U(t,s)D_X(s)$ in $s$ gives
\begin{equation}\label{eq:ode}
 D_X(t)=-\ii\beta\int_0^t U(t,s)\left(
 D_{[X,K_{BC}(s)]}(s)+[X,K(s)-K_{BC}(s)]U(s)\right)\dd s .
\end{equation}
The second commutator involves only terms touching $A$. We iterate
the first term using
\begin{equation}\label{eq:product}
 D_{X_1X_2}(s)=X_1D_{X_2}(s)+D_{X_1}(s)\tau_s^{BC}(X_2).
\end{equation}
On any set of diameter at most $r_H$ we can expand an operator in
products of single-site unitaries with sum of absolute coefficients
bounded by a constant times its norm. Indeed, in the tensor product
of shift and clock bases each coefficient is bounded by the operator
norm and the number of basis elements is bounded in terms of $D,d,r_H$.

By Eq.\eqref{eq:product} it therefore suffices to consider a single-site unitary
$X$ at $x\in Z$. Each step expands $[X,k_Y(s)]$ for $Y\ni x$ in such
products. If $Y$ meets $A$, the expansion of that term stops. Otherwise Eq.\eqref{eq:product} reduces it to single-site operators at $y\in Y$, with
a product of on-site unitaries on the left and a $BC$ unitary on the
right. Each step moves at most $r_H$. Since $|Y|$ is bounded, the sum of
absolute coefficients per step is $O(\beta\sum_{Y\ni x}\norm{k_Y(s)})\le a\beta J$.

A term reaching $A$ at step $n$ has the form
\begin{equation}
 U(t,s_1)P_1 U(s_1,s_2)P_2\cdots P_n U(s_n)R,
 \qquad t\ge s_1\ge\cdots\ge s_n\ge0 .
\end{equation}
Right multiplication by the $BC$ unitary $R$ preserves $\orderednorm{\cdot}$. Move each product $P_j$
of on-site unitaries to the left, conjugating the Hamiltonian at later
times without changing its range or strength. Left multiplication by
$P_j$ preserves $\orderednorm{\cdot}$ since its $C$ factor commutes past each $L_k$
in Eq.\eqref{eq:cost}. The key point is that the time intervals partition
$[0,t]$. Thus the entire product contributes only one factor of
$G_{A:C|B}(t)$, independently of $n$.

After $n$ steps the unexpanded terms have a single $D_{X_y}(s_n)$
in place of $U(s_n)$. Expanding it by Eq.\eqref{eq:difference} bounds the
total remainder by $2 G_{A:C|B}(t)(a\beta Jt)^n/n!$, which tends to
zero. Since reaching $A$ requires $nr_H\ge\dist(x,A)$, we obtain
\begin{equation}
 \frac{\orderednorm{D_X(t)}}{G_{A:C|B}(t)}
 \le\sum_{\substack{n\ge1\\nr_H\ge\dist(x,A)}}\frac{(a\beta Jt)^n}{n!}
 \le\E^{-\mu\dist(x,A)}\big(\exp(a\beta J\E^{\mu r_H}t)-1\big).
\end{equation}
This proves Eq.\eqref{eq:attached} since $\beta J\E^{\mu r_H}=\E^2(1+\beta J)$
and $v_0$ can be chosen sufficiently large.
\end{proof}

We sum the bound in Lemma~\ref{lem:local} over the terms touching $C$. For $y\in Z\cap C$
we have $\dist(Z,A)\ge\dist(y,A)-r_H$, so
\begin{equation}
 \beta\orderednorm{D_{K_R(s)}(s)}\lesssim
 G_{A:C|B}(s)\,vs\E^{vs}\,\beta J\E^{\mu r_H}
 \sum_{y\in C}\E^{-\mu\dist(y,A)} .
\end{equation}
A closest site in $A$ to $y\in C$ lies in $\partial A$. Since
$\mu=\eta+1/r_H$,
\begin{equation}
 \sum_{y\in C}\E^{-\mu\dist(y,A)}
 \le\E^{-\eta r}\sum_{x\in\partial A}\sum_{y\in\Lambda}
     \E^{-\dist(x,y)/r_H}\lesssim |\partial A|\E^{-\eta r}.
\end{equation}
Taking the supremum over $K(\cdot)$ in Eq.\eqref{eq:vol} thus gives the linear integral inequality
\begin{equation}
 G_{A:C|B}(t)\le 1+a' |\partial A| v^2\E^{-\eta r}
 \int_0^t s\E^{vs} G_{A:C|B}(s)\dd s .
\end{equation}
By Gronwall's inequality,
\begin{equation}\label{eq:close}
 \log\left(G_{A:C|B}(t)\right)\lesssim |\partial A|(vt)^2\E^{vt-\eta r}.
\end{equation}
The two integrations in Eqs.\eqref{eq:ode} and~\eqref{eq:vol} give the factor $t^2$ that cancels the singularity of the kernel in Proposition~\ref{prop:free-energy} at $t=0$.

The bound in Eq.\eqref{eq:close} grows exponentially in time, so it does not suffice to control the integral in Proposition~\ref{prop:free-energy} for all $\beta$. To obtain a complementary bound that grows linearly in time, we pass to the interaction picture with respect to $K_A(s)+K_{BC}(s)$.
Only the conjugates of terms $\beta k_Z(s)$ crossing $A:BC$ remain. The sum of their norms is
$O(\beta J\,|\partial A|)$ by the range bound. Expand each in products of on-site unitaries as
above. Conjugation by $U_A(s)U_{BC}(s)$ preserves the product form
across $A:BC$, as does multiplication of such products. Each is allowed
in Eq.\eqref{eq:cost}, so the $n$th Dyson term contributes at most
$(a''\beta J\,|\partial A|t)^n/n!$, including restoration of $U_A(t)U_{BC}(t)$.
Hence $\log\left(G_{A:C|B}(t)\right)\lesssim\beta J\,|\partial A|t$.

Taking $K(s)=H$ for all $s$ when $t\ge0$ and $K(s)=-H$ for all $s$ when $t<0$ gives $\orderednorm{\E^{-\ii\beta tH}}\le G_{A:C|B}(|t|)$. Combining the large-time bound with Eq.\eqref{eq:close} gives the following result.

\begin{Proposition}\label{prop:locality}
Let $H$ satisfy the assumptions of Section~\ref{sec:overview}, with $r=\dist(A,C)>r_H$ and $\beta J>0$. Then for all $t\in\RR$,
\begin{equation*}
 \log\left(\orderednorm{\E^{-\ii\beta tH}}\right)
 \lesssim |\partial A|\min\big\{v|t|,\ (vt)^2\E^{v|t|-\eta r}\big\},
\end{equation*}
where $v=v_0(1+\beta J)$ for a sufficiently large numerical constant $v_0$ and $\eta=(1+\log(1+1/(\beta J)))/r_H$.
\end{Proposition}

\section{A bound on Markov entropy decomposition}\label{sec:constants}

In this section, we combine Propositions~\ref{prop:free-energy} and~\ref{prop:locality} to bound the error of the Markov entropy decomposition. As shown in Section~\ref{sec:overview}, this bound, together with the area law for $r\le r_H$, implies Theorem~\ref{thm:arbitrary} and hence Theorem~\ref{thm:cmi} by taking $\rho=\sigma$.

\begin{proof}[Proof of Theorem~\ref{thm:med}]
Assume $r>r_H$ and $\beta J>0$. The exponent $v|t|-\eta r$ in Proposition~\ref{prop:locality} changes sign at $|t|=\eta r/v$. This determines the spatial decay rate. Indeed, since $\beta J\log(1+1/(\beta J))\le1$,
\begin{equation}
 \frac{\eta}{v}
 =\frac{1+\log(1+1/(\beta J))}{r_H v_0(1+\beta J)}
 \ge \frac{\log(1+1/(\beta J))}{r_H v_0}.
\end{equation}
We show that the relaxation gap is bounded by a constant times
$|\partial A| v \E^{-\eta r/(4v)}$. This gives Theorem~\ref{thm:med} with a numerical
constant $c>0$ satisfying $c r_H\le1$.

Let $T=\eta r/(2v)$. Suppose first that $T\ge1$. We split the integral in Proposition~\ref{prop:free-energy} at $|t|=T$. For $|t|\le T$, we use the quadratic bound in Proposition~\ref{prop:locality}. Since $t^2/\sinh^2(\pi t)$ is integrable, we obtain
\begin{equation}
 \int_{|t|\le T}\frac{\pi\log\left(\orderednorm{\E^{-\ii\beta tH}}\right)}{\sinh^2(\pi t)}\dd t
 \lesssim |\partial A| v^2\E^{-\eta r/2}
 \lesssim |\partial A| v\E^{-T/2}.
\end{equation}
In the last step we used $\eta r/2=vT$ and $v,T\ge1$.
For $|t|>T$, the linear bound gives
\begin{equation}
 \int_{|t|>T}\frac{\pi\log\left(\orderednorm{\E^{-\ii\beta tH}}\right)}{\sinh^2(\pi t)}\dd t
 \lesssim |\partial A| v\int_T^\infty t\E^{-2\pi t}\dd t
 \lesssim |\partial A| v\E^{-T/2}.
\end{equation}
Together these estimates give the claimed bound.

Now suppose $T<1$. Since $\E^{-T/2}$ is bounded below by a constant, a bound of order $\beta J|\partial A|$ suffices. For any consistent pair $(\omega_{AB},\omega_{BC})$, let $\tau=\omega_{AB}|_A\otimes\omega_{BC}$. By subadditivity, $S(\omega_{AB})-S(\omega_B)\le S(\omega_{AB}|_A)$. Since only interactions crossing the boundary of $A$ contribute to the energy difference, we obtain
\begin{equation}
 \F^\star-\FMED(\omega_{AB},\omega_{BC})
 \le \F(\tau)-\FMED(\omega_{AB},\omega_{BC})
 \lesssim \beta J|\partial A|.
\end{equation}
Taking a minimizing pair gives the desired bound.
\end{proof}

\section{Discussion}
\label{sec:discussion}

In this paper, we proved the global Markov conjecture~\cite{kuwahara2024clustering} and several strengthenings of it. An important new technical ingredient is Proposition~\ref{prop:free-energy}, which may lead to other applications. For instance, it would be interesting to use this approach to extend the approximation guarantees for the Markov entropy decomposition~\cite{scalet2025classical} and to sharpen bounds on the decay of conditional mutual information in systems with power-law interactions~\cite{rosaruiz2026static,yang2026improved}. We leave such studies for future work.

\emph{Note added.} Related results were obtained concurrently and independently by Kuwahara and Nishikawa and by Yang.

\section*{Acknowledgments}
The author acknowledges support from the NSF under award number PHY-2337931 and from a Sloan Research Fellowship.

\bibliographystyle{unsrtlinks}
{\hypersetup{urlcolor=black}
\bibliography{references}}

\begin{thebibliography}{10}

\bibitem{kitaev2003fault}
A.~Yu. Kitaev.
\newblock \href {https://doi.org/10.1016/S0003-4916(02)00018-0} {Fault-tolerant
  quantum computation by anyons}.
\newblock {\em Ann. Phys.}, 303:2--30, 2003.

\bibitem{Levin2006}
Michael Levin and Xiao-Gang Wen.
\newblock \href {https://doi.org/10.1103/PhysRevLett.96.110405} {Detecting
  topological order in a ground state wave function}.
\newblock {\em Phys. Rev. Lett.}, 96:110405, 2006.

\bibitem{Kitaev2006}
Alexei Kitaev and John Preskill.
\newblock \href {https://doi.org/10.1103/PhysRevLett.96.110404} {Topological
  entanglement entropy}.
\newblock {\em Phys. Rev. Lett.}, 96:110404, 2006.

\bibitem{kim2023universal}
Isaac~H. Kim, Michael Levin, Ting-Chun Lin, Daniel Ranard, and Bowen Shi.
\newblock \href {https://doi.org/10.1103/PhysRevLett.131.166601} {Universal
  lower bound on topological entanglement entropy}.
\newblock {\em Phys. Rev. Lett.}, 131:166601, 2023.

\bibitem{shi2020fusion}
Bowen Shi, Kohtaro Kato, and Isaac~H Kim.
\newblock \href {https://doi.org/10.1016/j.aop.2020.168164} {Fusion rules from
  entanglement}.
\newblock {\em Ann. Phys.}, 418:168164, 2020.

\bibitem{sang2025stability}
Shengqi Sang and Timothy~H. Hsieh.
\newblock \href {https://doi.org/10.1103/PhysRevLett.134.070403} {Stability of
  mixed-state quantum phases via finite {Markov} length}.
\newblock {\em Phys. Rev. Lett.}, 134:070403, 2025.

\bibitem{lieb1973proof}
Elliott~H. Lieb and Mary~Beth Ruskai.
\newblock \href {https://doi.org/10.1063/1.1666274} {Proof of the strong
  subadditivity of quantum-mechanical entropy}.
\newblock {\em J. Math. Phys.}, 14:1938--1941, 1973.

\bibitem{petz1988sufficiency}
D{\'e}nes Petz.
\newblock \href {https://doi.org/10.1093/qmath/39.1.97} {Sufficiency of
  channels over {von Neumann} algebras}.
\newblock {\em Q. J. Math.}, 39(1):97--108, 1988.

\bibitem{hayden2004structure}
Patrick Hayden, Richard Jozsa, D{\'e}nes Petz, and Andreas Winter.
\newblock \href {https://doi.org/10.1007/s00220-004-1049-z} {Structure of
  states which satisfy strong subadditivity of quantum entropy with equality}.
\newblock {\em Commun. Math. Phys.}, 246:359--374, 2004.

\bibitem{fawzi2015quantum}
Omar Fawzi and Renato Renner.
\newblock \href {https://doi.org/10.1007/s00220-015-2466-x} {Quantum
  conditional mutual information and approximate {M}arkov chains}.
\newblock {\em Commun. Math. Phys.}, 340(2):575--611, 2015.

\bibitem{brown2012quantum}
Winton Brown and David Poulin.
\newblock \href {https://doi.org/10.48550/arXiv.1206.0755} {Quantum {Markov}
  networks and commuting {Hamiltonians}}.
\newblock {\em arXiv preprint arXiv:1206.0755}, 2012.

\bibitem{kato2019quantum}
Kohtaro Kato and Fernando G. S.~L. Brand{\~a}o.
\newblock \href {https://doi.org/10.1007/s00220-019-03485-6} {Quantum
  approximate {Markov} chains are thermal}.
\newblock {\em Commun. Math. Phys.}, 370:117--149, 2019.

\bibitem{kuwahara2024clustering}
Tomotaka Kuwahara.
\newblock \href {https://doi.org/10.48550/arXiv.2407.05835} {Clustering of
  conditional mutual information and quantum {Markov} structure at arbitrary
  temperatures}.
\newblock {\em arXiv preprint arXiv:2407.05835}, 2024.

\bibitem{chen2025quantum}
Chi-Fang Chen and Cambyse Rouz{\'e}.
\newblock Quantum {G}ibbs states are locally {M}arkovian.
\newblock {\em arXiv preprint arXiv:2504.02208}, 2025.

\bibitem{kato2025clustering}
Kohtaro Kato and Tomotaka Kuwahara.
\newblock \href {https://doi.org/10.48550/arXiv.2504.02235} {Clustering of
  conditional mutual information via quantum belief-propagation channels}.
\newblock {\em arXiv preprint arXiv:2504.02235}, 2025.

\bibitem{bakshi2025dobrushin}
Ainesh Bakshi, Allen Liu, Ankur Moitra, and Ewin Tang.
\newblock \href {https://doi.org/10.48550/arXiv.2510.08542} {A {Dobrushin}
  condition for quantum {Markov} chains: Rapid mixing and conditional mutual
  information at high temperature}.
\newblock {\em arXiv preprint arXiv:2510.08542}, 2025.

\bibitem{kim2026uniformly}
Andrew~D. Kim, Tai~Hsuan Yang, and Jong~Yeon Lee.
\newblock \href {https://doi.org/10.48550/arXiv.2611.26626} {High-temperature
  {Gibbs} states are uniformly {Markovian} and trivial}.
\newblock {\em arXiv preprint arXiv:2611.26626}, 2026.

\bibitem{kuwahara2020clustering}
Tomotaka Kuwahara, Kohtaro Kato, and Fernando G. S.~L. Brand{\~a}o.
\newblock \href {https://doi.org/10.1103/PhysRevLett.124.220601} {Clustering of
  conditional mutual information for quantum {Gibbs} states above a threshold
  temperature}.
\newblock {\em Phys. Rev. Lett.}, 124:220601, 2020.

\bibitem{kuwahara2025erratum}
Tomotaka Kuwahara, Kohtaro Kato, and Fernando G. S.~L. Brand{\~a}o.
\newblock \href {https://doi.org/10.1103/PhysRevLett.134.199901} {Erratum:
  Clustering of conditional mutual information for quantum {Gibbs} states above
  a threshold temperature [{Phys. Rev. Lett.} 124, 220601 (2020)]}.
\newblock {\em Phys. Rev. Lett.}, 134:199901, 2025.

\bibitem{yang2026improved}
Tai~Hsuan Yang.
\newblock \href {https://doi.org/10.48550/arXiv.2609.38007} {Improved estimate
  of local {Markovianity} for quantum {Gibbs} states}.
\newblock {\em arXiv preprint arXiv:2609.38007}, 2026.

\bibitem{poulin2011markov}
David Poulin and Matthew~B. Hastings.
\newblock \href {https://doi.org/10.1103/PhysRevLett.106.080403} {Markov
  entropy decomposition: A variational dual for quantum belief propagation}.
\newblock {\em Phys. Rev. Lett.}, 106(8):080403, 2011.

\bibitem{ferris2013algorithms}
Andrew~J. Ferris and David Poulin.
\newblock \href {https://doi.org/10.1103/PhysRevB.87.205126} {Algorithms for
  the {Markov} entropy decomposition}.
\newblock {\em Phys. Rev. B}, 87:205126, 2013.

\bibitem{scalet2025classical}
Samuel~O. Scalet, Angela Capel, Anirban~N. Chowdhury, Hamza Fawzi, Omar Fawzi,
  Isaac~H. Kim, and Arkin Tikku.
\newblock \href {https://doi.org/10.48550/arXiv.2504.17405} {Classical
  estimation of the free energy and quantum {Gibbs} sampling from the {Markov}
  entropy decomposition}.
\newblock {\em arXiv preprint arXiv:2504.17405}, 2025.

\bibitem{junge2018universal}
Marius Junge, Renato Renner, David Sutter, Mark~M. Wilde, and Andreas Winter.
\newblock \href {https://doi.org/10.1007/s00023-018-0716-0} {Universal recovery
  maps and approximate sufficiency of quantum relative entropy}.
\newblock {\em Ann. Henri Poincar{\'e}}, 19(10):2955--2978, 2018.

\bibitem{reed1975methods}
Michael Reed and Barry Simon.
\newblock {\em Methods of Modern Mathematical Physics {II}: {F}ourier Analysis,
  Self-Adjointness}.
\newblock Academic Press, New York, 1975.

\bibitem{calabrese2004entanglement}
Pasquale Calabrese and John Cardy.
\newblock \href {https://doi.org/10.1088/1742-5468/2004/06/P06002}
  {Entanglement entropy and quantum field theory}.
\newblock {\em Journal of Statistical Mechanics: Theory and Experiment},
  2004(06):P06002, 2004.

\bibitem{bergamaschi2025structural}
Thiago Bergamaschi, Chi-Fang Chen, and Umesh Vazirani.
\newblock \href {https://arxiv.org/abs/2510.08538} {A structural theory of
  quantum metastability: {Markov} properties and area laws}.
\newblock {\em arXiv preprint arXiv:2510.08538}, 2025.

\bibitem{wolf2008area}
Michael~M. Wolf, Frank Verstraete, Matthew~B. Hastings, and J.~Ignacio Cirac.
\newblock \href {https://doi.org/10.1103/PhysRevLett.100.070502} {Area laws in
  quantum systems: Mutual information and correlations}.
\newblock {\em Phys. Rev. Lett.}, 100(7):070502, 2008.

\bibitem{globerson2007approximate}
Amir Globerson and Tommi Jaakkola.
\newblock \href {https://proceedings.mlr.press/v2/globerson07a.html}
  {Approximate inference using conditional entropy decompositions}.
\newblock In {\em Proceedings of the Eleventh International Conference on
  Artificial Intelligence and Statistics}, volume~2 of {\em Proc. Mach. Learn.
  Res.}, pages 131--138, 2007.

\bibitem{fawzi2024entropy}
Hamza Fawzi, Omar Fawzi, and Samuel~O. Scalet.
\newblock \href {https://doi.org/10.1063/5.0159108} {Entropy constraints for
  ground energy optimization}.
\newblock {\em J. Math. Phys.}, 65(3):032201, 2024.

\bibitem{fawzi2024certified}
Hamza Fawzi, Omar Fawzi, and Samuel~O. Scalet.
\newblock \href {https://doi.org/10.1038/s41467-024-51592-3} {Certified
  algorithms for equilibrium states of local quantum {Hamiltonians}}.
\newblock {\em Nat. Commun.}, 15:7394, 2024.

\bibitem{hastings2004lsm}
Matthew~B. Hastings.
\newblock \href {https://doi.org/10.1103/PhysRevB.69.104431}
  {{Lieb--Schultz--Mattis} in higher dimensions}.
\newblock {\em Phys. Rev. B}, 69:104431, 2004.

\bibitem{hastings2010locality}
Matthew~B. Hastings.
\newblock \href {https://doi.org/10.48550/arXiv.1008.5137} {Locality in quantum
  systems}.
\newblock {\em Les Houches lecture notes, arXiv:1008.5137}, 2010.

\bibitem{hastings2007quantum}
Matthew~B. Hastings.
\newblock \href {https://doi.org/10.1103/PhysRevB.76.201102} {Quantum belief
  propagation: An algorithm for thermal quantum systems}.
\newblock {\em Phys. Rev. B}, 76(20):201102, 2007.

\bibitem{kuwahara2021improved}
Tomotaka Kuwahara, {\'A}lvaro~M. Alhambra, and Anurag Anshu.
\newblock \href {https://doi.org/10.1103/PhysRevX.11.011047} {Improved thermal
  area law and quasilinear time algorithm for quantum {Gibbs} states}.
\newblock {\em Phys. Rev. X}, 11(1):011047, 2021.

\bibitem{capel2025decay}
{\'A}ngela Capel, Massimo Moscolari, Stefan Teufel, and Tom Wessel.
\newblock \href {https://doi.org/10.1007/s00220-024-05198-x} {From decay of
  correlations to locality and stability of the {Gibbs} state}.
\newblock {\em Commun. Math. Phys.}, 406(2):43, 2025.

\bibitem{sutter2017multivariate}
David Sutter, Mario Berta, and Marco Tomamichel.
\newblock \href {https://doi.org/10.1007/s00220-016-2778-5} {Multivariate trace
  inequalities}.
\newblock {\em Commun. Math. Phys.}, 352(1):37--58, 2017.

\bibitem{haah2021quantum}
Jeongwan Haah, Matthew~B. Hastings, Robin Kothari, and Guang~Hao Low.
\newblock \href {https://doi.org/10.1137/18M1231511} {Quantum algorithm for
  simulating real time evolution of lattice {H}amiltonians}.
\newblock {\em SIAM J. Comput.}, 52(6):FOCS18\char45 250--FOCS18\char45 284,
  2021.

\bibitem{rosaruiz2026static}
Paul Rosa-Ruiz, Matteo Scandi, {\'A}ngela Capel, and {\'A}lvaro~M. Alhambra.
\newblock \href {https://doi.org/10.48550/arXiv.2606.28054} {Static features
  from mixing in short- and long-range {Lindbladians}: {Markov} property and
  correlations}.
\newblock {\em arXiv preprint arXiv:2606.28054}, 2026.

\end{thebibliography}

\end{document}